\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[hmargin=1.1in,vmargin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T^3}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\dv}{\,d\mu}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\divg}{\operatorname{div}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\title[Weak fields and cosmological expansion]{A weak-field bound on cosmological expansion\\ with no bound on the density}
\author{Chris Ozols}
\date{December 31, 2026}
\subjclass[2020]{83F05 (primary), 83C05, 53C50 (secondary)}
\keywords{cosmological backreaction, Einstein equations, spatial averaging, dominant energy condition, dust}

\begin{document}

\begin{abstract}
How far can clumped matter shift the average expansion of the universe if gravity is weak everywhere?
Fix a compact time interval of positive length, a positive $C^2$ scale factor $a$ near it for a spatially flat FLRW universe, and a cosmological constant $\Lambda$.
On the unit three-torus we use a periodic model in the zero-shift gauge
$g=-(1+2\Phi)\,dt^2+a^2(1-2\Psi)|dx|^2$.
Both potentials have smooth spatially periodic lifts to $\R\times\R^3$. Throughout the slab assume $|\Phi|,|\Psi|\le h$ and the dominant energy condition for the Einstein source with $\Lambda$.
For sufficiently small $h\ge0$, on every slice including the ends, the proper-volume integral of $(u-a'/a)^2$ is at most $Ch$. Here $u=b_t/(Nb)$ is one third of the local expansion rate of the slices, with $b=a\sqrt{1-2\Psi}$ and $N=\sqrt{1+2\Phi}$. Only $a$, the interval and $\Lambda$ enter the constants. We assume no bounds on density, total energy or derivatives of the potentials.
Both the proper-volume mean of $u$ and one third of the logarithmic derivative of volume are within $C\sqrt h$ of $a'/a$.
For $a=t^{2/3}$ on $[1,2]$ and $\Lambda=0$, a spatially uniform oscillation attains this order. Adding a static spatial factor keeps the shift and permits arbitrarily high density contrast.
Only the spatial means of the potentials can cause errors of larger order than $h^{3/2}$. If both means vanish at every time, both errors are at most $Ch^{3/2}$, and this power is best possible, again with arbitrarily high density contrast.
If $H=a'/a$ satisfies the zero-pressure equation $\Lambda-2H'-3H^2=0$, both errors are at most $Ch$ for nonnegative single-stream dust with smooth spatially periodic density and four-velocity on all spacetime.
AI systems found the proofs. All seven theorems have been proved in Lean~4 (Section~\ref{sec:provenance}).
\end{abstract}

\maketitle

\section{Introduction}

Small changes in the metric can have large derivatives. Expansion depends on one such derivative. Shao-Jiang Wang gives this criterion for a solution in entry~25 of a list dated September~2, 2026~\cite{W}.
\begin{quote}
Under explicit weak-metric but nonlinear-density assumptions, prove a quantitative upper bound on the difference between an averaged expansion observable and its FLRW value.
\end{quote}
Wang leaves the assumptions, observable and size of the bound open. Our answer compares whole slices at equal $t$ with a fixed Friedmann--Lema\^{i}tre--Robertson--Walker (FLRW) universe. Squaring first prevents cancellation. Divide by $|H|$ for relative errors when $H\ne0$. Under the hypotheses of Theorem~\ref{thm:rates}, in units $8\pi G=1$, $0\le(\av{\rho}+\Lambda)/3-\av{u}^2\le Ch$ for proper-volume means and normal-frame density $\rho$.

Buchert~\cite{B1,B2} derived averaged equations for dust and irrotational perfect fluids. Green and Wald~\cite{GW1} obtained a trace-free effective stress tensor satisfying the weak energy condition in a weak limit with bounded first derivatives. Our bound for the averages combines standard 3+1 equations~\cite{Gou} with an interpolation argument in time of the kind used by Landau~\cite{Landau,Sh}. Both tools are known.

\subsection*{Limits of the result}
Our estimates concern two rates in this gauge on the full torus. We do not bound acceleration or light-cone distances. For the debate on whether structure formation alone can explain the observed acceleration, see~\cite{GW3,Debate}. The examples of order $\sqrt h$, with and without density peaks, use the same uniform oscillation. They do not show that clumping causes the shift. Theorem~\ref{thm:means} separates this uniform part from the rest: without it the shift is at most of order $h^{3/2}$. The example that attains this smaller order (Theorem~\ref{thm:zero}) combines a standing wave with a static term that gives the density peak. We do not claim that the peak causes the shift.

\section{The model and the mean-square bound}\label{sec:model}

Fix $I=[l,r]$, $l<r$, $\Lambda\in\R$ and $a\colon\R\to\R$ positive and $C^2$ in a neighborhood of $I$. Write $H=a'/a$. Our coordinates on $I\times\T$ have zero shift, with $\T=\R^3/\mathbb Z^3$. Set
\[
 g=-N^2dt^2+b^2|dx|^2,\qquad N=\sqrt{1+2\Phi},\quad
 b=a\sqrt{1-2\Psi},\quad w=\log b .
\]
We take $8\pi G=c=1$, $\Ric(X,Y)=\operatorname{tr}(Z\mapsto R(Z,X)Y)$ with $R(X,Y)=[\nabla^g_X,\nabla^g_Y]-\nabla^g_{[X,Y]}$, and $T=\Ric-\tfrac12\operatorname{Scal}_g\,g+\Lambda g$.
For $0\le h\le1/4$ call $\Phi,\Psi$ \emph{admissible} if they are smooth on $\R\times\R^3$, of period one in each spatial coordinate, and on the entire closed slab
\[
 |\Phi|,|\Psi|\le h,\qquad T(X,Y)\ge0\quad\text{for all future causal } X,Y .
\]
The future cone is given by $X^0\ge0$ and $g(X,X)\le0$. The inequality for $T$ is the dominant energy condition.

Write $\nu=N^{-1}\partial_t$, $u=w_t/N$, $v=u-H$, $\rho=T(\nu,\nu)$ and $S=b^{-2}\sum_i T_{ii}$ for spatial indices $i=1,2,3$. The standard formulas for the expansion of the future unit normal~\cite[(3.20), (3.27)]{Gou} give $\divg_g\nu=(Nb^3)^{-1}\partial_t(b^3)=3u$. Use
\[
 d\mu=b^3dx,\quad V=\int_{\T}\dv,\quad
 \av{f}=V^{-1}\int_{\T}f\dv,\quad n=\av{u},\quad d=\tfrac13(\log V)'.
\]
Write $M=\int_{\T}\rho\dv$ for total energy. Torus integrals use $[0,1)^3$. At the ends we differentiate the extensions. Each of $N,b,V$ is bounded above and away from zero. Throughout, $C$ may increase and depends only on $I,a,\Lambda$, as do constants in $O(\cdot)$. The mean value theorem gives
\begin{equation}\label{eq:small}
 |N-1|+|w-\log a|+|b^3-a^3|+|1-a/b|\le Ch .
\end{equation}

\begin{theorem}\label{thm:square}
For every $I,a,\Lambda$ as above there are $C>0$ and $0<\delta\le1/4$ such that for $0\le h\le\delta$ and every admissible pair,
\[
 \int_{\T}(u-H)^2\dv\le Ch\qquad(t\in I).
\]
\end{theorem}

\subsection*{Equations}
We record the $3+1$ equations~\cite[Ch.~4 and (6.90)]{Gou} in our conventions. Spatial derivatives $\nabla,\Delta,\divg$ without a metric subscript are Euclidean. Put $E=|\nabla w|^2$ and $A=\Ric(\nu,\nu)=(\rho+S)/2-\Lambda$, by tracing Einstein's equation. Then
\begin{align}
 b^2\rho+E&=b^2(3u^2-\Lambda)-2\Delta w,\qquad T_{0i}=-2N u_i,\label{eq:constraint}\\
 b^3 u_t&=\tfrac13\divg(b\nabla N)-Nb^3(u^2+A/3).\label{eq:time}
\end{align}
Indeed, for $\gamma=b^2|dx|^2$ the second fundamental form is $K=-\gamma_t/(2N)=-u\gamma$. The constraints read
$2(\rho+\Lambda)=R_\gamma+(\operatorname{tr}K)^2-|K|_\gamma^2$ and
$-T_{0i}/N=D^jK_{ji}-D_i\operatorname{tr}K$, with $D$ the connection of $\gamma$. The trace evolution is $\partial_t\operatorname{tr}K=-\Delta_\gamma N+N(|K|_\gamma^2+A)$.
Here $\Delta_\gamma N=b^{-3}\divg(b\nabla N)$, and the conformal change formula~\cite{LP} gives
\[
 (\Ric_\gamma)_{ij}=-w_{ij}+w_iw_j-\delta_{ij}(\Delta w+E),
 \qquad R_\gamma=-2b^{-2}(2\Delta w+E).
\]
These give~\eqref{eq:constraint} and~\eqref{eq:time}. For $N=1$ we will also use
\begin{equation}\label{eq:stress}
 T_{ij}=b^2(\Lambda-2u_t-3u^2)\delta_{ij}
             +\delta_{ij}\Delta w-w_{ij}+w_iw_j .
\end{equation}
In fact the spatial Ricci block of $g$ is then $\Ric_\gamma-\partial_tK+(\operatorname{tr}K)K-2K\gamma^{-1}K=\Ric_\gamma+(u_t+3u^2)\gamma$. Tracing with $A=-3(u_t+u^2)$ gives~\eqref{eq:stress}.

Testing $T$ on $\nu$ and $\nu\pm e$, for unit spatial $e$, gives $\rho\ge0$ and $|T(\nu,e)|\le\rho$. Pairing opposite signs gives $T(e,e)\le\rho$, and adding the two same-sign tests gives $T(e,e)\ge-\rho$. Thus
\begin{equation}\label{eq:dec}
 |S|\le3\rho,\qquad |A|\le 2\rho+|\Lambda|,\qquad
 2|\nabla v|\le b\rho ,
\end{equation}
where the last bound uses~\eqref{eq:constraint} in the gradient direction.

\subsection*{Two integrals}
For a fixed smooth $\phi$ on $\T$ or of compact support on its cover, set
\[
 F_\phi=\int\phi b^3v\,dx,\qquad Z_\phi=\tfrac13\int\phi(b^3-a^3)\,dx .
\]
We may differentiate by compactness and continuity. Since $(b^3)_t=3Nub^3$, equation~\eqref{eq:time} yields
\begin{align}
 Z_\phi'-F_\phi&=\int\phi\big[b^3(N-1)u+H(b^3-a^3)\big]\,dx,\label{eq:Z}\\
 F_\phi'&=\int\phi b^3\big[N(3uv-u^2-A/3)-H'\big]\,dx
       +\tfrac13\int(N-1)\divg(b\nabla\phi)\,dx .\label{eq:F}
\end{align}
We integrated the lapse term twice by parts. No derivative of $N$ remains.

For $\phi=1$ on the torus write $F,Z$. Put $Y=\rho+\Lambda-3u^2=R_\gamma/2$. Integrating~\eqref{eq:constraint} first as it stands and then after multiplication by $b$ gives
\begin{equation}\label{eq:Y}
 \int_{\T} b^2Y\,dx=-\int_{\T} E\,dx,\qquad
 \int_{\T}Y\dv=\int_{\T} bE\,dx\ge0 ,
\end{equation}
since $\nabla b=b\nabla w$. The second identity is Goel's Theorem~4~\cite{Goel} with conformal factor $\sqrt b$. See~\cite{Lich} for the conformal method and~\cite[(2.2)]{LL} for a general divergence formula.

\begin{proof}[Proof of Theorem~\ref{thm:square}]
When $h=0$, $b=a$ and $N=1$ on the slab, so $v=0$ by differentiation and continuity. Take $h>0$ with $\sqrt h\le(r-l)/2$. Let $Q_s(c)=c+[-s,s]^3$ on the cover. In local integrals the measure is $dx$ and concentric cubes may be written $Q_s$.

Suppose for some $0<R\le\sqrt h$ that
\begin{equation}\label{eq:trial}
 \int_{Q_s(c)} v^2\le hs
 \quad (0<s\le R,\ c\in\R^3,\ t\in I).
\end{equation}
We improve $hs$ to $Ch^2s$ by using time intervals of length $s$ at each scale.

\smallskip\noindent\emph{Local energy.}
Since $s^3\le hs$ and $u=H+v$, we have $\int_{Q_s}(1+u^2)\le Chs$. Scale a fixed smooth cutoff to $\phi$ supported in $Q_s$, with $0\le\phi\le1$ and $\phi=1$ on $Q_{s/2}$. Thus $|\nabla\phi|\le C/s$, $|\Delta\phi|\le C/s^2$. Integrate~\eqref{eq:constraint} twice by parts to get
\[
 \int\phi(b^2\rho+E)
  =\int\phi b^2(3u^2-\Lambda)-2\int(w-\log a)\Delta\phi\le Chs .
\]
Both terms on the left are nonnegative. Use~\eqref{eq:dec} on $Q_{s/2}$, then cover $Q_{3s}$ by $6^3$ cubes of radius $s/2$, applying the same argument at each center. This gives
\begin{equation}\label{eq:local}
 \int_{Q_{3s}}(\rho+E+|\nabla v|)\le Chs .
\end{equation}

\smallskip\noindent\emph{From a signed integral to an absolute one.}
By~\eqref{eq:F}, $|F_\phi'|\le Chs$. Indeed the first integral is bounded by $C\int_{Q_s}(1+u^2+\rho)$, and the second by
\[
 Ch\int_{Q_s}(s^{-2}+s^{-1}|\nabla w|)\le Ch\int_{Q_s}(2s^{-2}+E)\le Chs .
\]
Cauchy--Schwarz gives $\int_{Q_s}|u|\le C\sqrt h\,s^2$. Hence $|Z_\phi|\le Chs^3$ and $|Z_\phi'-F_\phi|\le Chs^2$ by~\eqref{eq:small} and~\eqref{eq:Z}. For any $t\in I$, one of $[t-s,t]$, $[t,t+s]$ lies in $I$. There the mean value theorem gives a point with $|Z_\phi'|\le Chs^2$, so $|F_\phi(t)|\le Chs^2$ by the derivative bound.

Consequently $\bar v=F_\phi/\int\phi b^3$ satisfies $|\bar v|\le Ch/s$, since $\int\phi b^3\ge s^3/C$. For every $C^1$ function $f$ and $|z|_\infty\le2s$,
\begin{equation}\label{eq:trans}
 \int_{Q_s}|f(y+z)-f(y)|\,dy\le |z|\int_{Q_{3s}}|\nabla f|
\end{equation}
by integrating along $y+\tau z$, $0\le\tau\le1$, and translating the cube. Since the normalized weight is bounded by $C/s^3$, we have
\[
 \int_{Q_s}|v-\bar v|
 \le \frac C{s^3}\int_{Q_{2s}(0)}\int_{Q_s}|v(y+z)-v(y)|\,dy\,dz
 \le Cs\int_{Q_{3s}}|\nabla v|.
\]
Together with~\eqref{eq:local} this proves, for a fixed $J\ge1$,
\begin{equation}\label{eq:one}
 \int_{Q_s(c)}|v|\le Jh s^2
 \quad(0<s\le R,\ c\in\R^3,\ t\in I).
\end{equation}

\smallskip\noindent\emph{Squaring the estimate.}
We prove a local version of the endpoint inequality of Ledoux~\cite[Theorem~1, $p=1$, $q=2$]{Led} by truncation. See Van Schaftingen~\cite{VS} for related interpolation using ball averages.

For $j\ge0$ let $s_j=2^{-j}s$, $\lambda_j=Jh/s_j$. Take a smooth function $\eta$ between zero and one, zero on $[-1,1]$ and one outside $(-2,2)$. Put $g_j=\lambda_j\eta(v/\lambda_j)$. Then $0\le g_j\le|v|$, and
$\sum_j|\nabla g_j|\le C|\nabla v|$ since the strips $\lambda_j<|v|<2\lambda_j$ are disjoint. Let $m_j(y)$ be the mean of $g_j$ on $Q_{s_j}(y)$. By~\eqref{eq:one}, $m_j\le\lambda_j/8$. Averaging~\eqref{eq:trans} in $z\in Q_{s_j}(0)$ gives
\[
 \int_{Q_s}|g_j-m_j|\le Cs_j\int_{Q_{3s}}|\nabla g_j|.
\]
On $2\lambda_j\le |v|<4\lambda_j$ we have $g_j=\lambda_j$ and $v^2\le32\lambda_j|g_j-m_j|$. These bands cover $|v|\ge2\lambda_0$, and only finitely many meet the fixed cube. Thus
\begin{equation}\label{eq:improve}
 \int_{Q_s} v^2\le 32s^3\lambda_0^2+CJh\int_{Q_{3s}}|\nabla v|
 \le C_* h^2s
\end{equation}
with a fixed $C_*>0$ independent of $R$ and the solution.

\smallskip\noindent\emph{All scales.}
For this solution the maximum of $s^{-1}\int_{Q_s(c)}v^2$ over $t\in I$ and $c\in[0,1]^3$ is continuous in $s$ and starts at zero. Indeed the expression is $s^2\int_{Q_1(0)}v(t,c+sy)^2\,dy$, jointly continuous on a compact set for $0\le s\le\sqrt h$. If the maximum first reached $h$ at $R$, periodicity would give~\eqref{eq:trial}, and~\eqref{eq:improve} would give $h\le C_*h^2$. Choose $\delta=\min(1/4,(r-l)^2/4,1/(2C_*))$. For $0<h\le\delta$ there is no such crossing. Apply~\eqref{eq:improve} at $s=\sqrt h$ and cover the unit cell by at most $\lceil1/s\rceil^3\le8s^{-3}$ cubes. Since $b^3\le C$, the desired integral is at most $Ch^2s^{-2}=Ch$.
\end{proof}

\section{The two averages and the mean density}

\begin{theorem}\label{thm:rates}
For every $I,a,\Lambda$ as in Section~\ref{sec:model} there are $C>0$ and $0<\delta\le1/4$ with the following property. Take $0\le h\le\delta$, any admissible pair and $t\in I$. Then $V>0$. With
\[
 z=(\av{\rho}+\Lambda)/3,\qquad q=\begin{cases}
 -\sqrt z& H<0,\\ \sqrt z& H\ge0,
 \end{cases}
\]
we have
\begin{align*}
 \max(|n-H|,|d-H|)&\le C\sqrt h, & |n-d|&\le Ch,\\
 |H|\max(|n-q|,|d-q|)&\le Ch, & 0\le z-n^2&\le Ch .
\end{align*}
\end{theorem}

The comparison with the rate inferred from the instantaneous mean density is weighted by $|H|$. It says nothing at $H=0$.

\begin{proof}
The volume bound in Section~\ref{sec:model} and Theorem~\ref{thm:square} give
\[
 (n-H)^2+\av{(u-n)^2}=\av{v^2}\le Ch .
\]
Thus $\av{u^2}\le C$. Since $V'=3V\av{Nu}$, we have $d=\av{Nu}$ and $|d-n|=|\av{(N-1)u}|\le Ch$, proving the first line. The first identity in~\eqref{eq:Y} gives $\int b^2\rho\,dx\le\int b^2(3u^2+|\Lambda|)\,dx\le C$. Hence $M\le C$ by positivity, and $\av{|Y|}\le C$. Using both identities,
\[
 0\le\av{Y}\le\av{(1-a/b)Y}\le Ch,\qquad
 z-n^2=\av{(u-n)^2}+\tfrac13\av{Y}.
\]
The equality for $z-n^2$ is the averaged Hamiltonian constraint~\cite{CP,B1,BMR} in this geometry. In particular $z\ge n^2$. Since $(\sqrt z-|n|)^2\le z-n^2$,
\[
 |H-q|=\big||H|-\sqrt z\big|\le |H-n|+\sqrt{z-n^2}\le C\sqrt h .
\]
Now $|n-q|\le C\sqrt h$ and $|H|\le|H+q|\le |H-n|+|n+q|$. Multiply by $|n-q|$ and use $|n+q||n-q|=z-n^2$. This gives $|H||n-q|\le Ch$. The bound for $d$ follows since $H$ is bounded.
\end{proof}

\section{The uniform part}\label{sec:means}

Write $\bar f=\int_{\T}f\,dx$ for the plain coordinate mean.

\begin{theorem}\label{thm:means}
For every $I,a,\Lambda$ as in Section~\ref{sec:model} there are $C>0$ and $0<\delta\le1/4$ such that for $0\le h\le\delta$, every admissible pair and every $t\in I$,
\[
 |d-H+\bar\Psi'|\le Ch^{3/2},\qquad
 |n-H+\bar\Psi'+H\bar\Phi|\le Ch^{3/2}.
\]
If $\bar\Phi=\bar\Psi=0$ at every $t\in I$, then $\max(|n-H|,|d-H|)\le Ch^{3/2}$.
\end{theorem}

The linear terms on the left have perturbative precedents. Behrend, Brown and Robbers~\cite[(32)]{BBR} give a perturbative volume rate for equal potentials. Clarkson, Ananda and Larena~\cite[(58)]{CAL} average the projected fluid expansion to second order. Umeh, Larena and Clarkson~\cite[(B1), (B2)]{ULC} give both normal expansion averages to second order, with equal first-order potentials and with the products of $\Psi$ and $\Psi_t$ that enter below. Adamek, Clarkson, Durrer and Kunz~\cite{A1} and Adamek et al.~\cite{A2} relate the linear terms to a homogeneous mode, and Adamek, Daverio, Durrer and Kunz~\cite[Sec.~5.3]{gev} show how such a mode can be absorbed, to leading order, into a redefinition of the background scale factor and time coordinate. New here, as far as we know, are the size of the remainder, which holds without any bound on density or derivatives, and its optimality in Theorem~\ref{thm:zero}.

Thus an error of larger order than $h^{3/2}$ can only come from the spatial means of the potentials. No mean has to vanish for this, and the matter need not be dust. The means refer to the fixed comparison $a$. Absorbing them into the scale factor and the time coordinate would change the universe that serves as the comparison.

\begin{proof}
Put $B=1-2\Psi\in[1/2,3/2]$, so that $b=a\sqrt B$ and $Nu=H-\Psi_t/B$. Hence
\[
 \Psi_t=-B\big[N(u-H)+(N-1)H\big].
\]
Theorem~\ref{thm:square}, the lower bound on $b$ and Cauchy--Schwarz give $\int_{\T}|u-H|\,dx\le C\sqrt h$, and $|N-1|\le Ch$. Therefore
\begin{equation}\label{eq:psit}
 \int_{\T}|\Psi_t|\,dx\le C\sqrt h .
\end{equation}
Put $D=\int_{\T}B^{3/2}dx$, so $V=a^3D$. From $V'=3\int Nu\dv$ and $\bar\Psi'=\int\Psi_t\,dx$,
\begin{equation}\label{eq:dexact}
 d-H=-\frac1D\int_{\T}\sqrt B\,\Psi_t\,dx,\qquad
 d-H+\bar\Psi'=\frac1D\Big[(D-1)\bar\Psi'+\int_{\T}(1-\sqrt B)\Psi_t\,dx\Big].
\end{equation}
Here $|D-1|$ and $|1-\sqrt B|$ are at most $Ch$ and $D\ge1/3$, so~\eqref{eq:psit} gives the first bound. Next, $n-d=\av{(N^{-1}-1)Nu}$, that is
\[
 n-d=\frac1D\int_{\T}(N^{-1}-1)\Big(H-\frac{\Psi_t}B\Big)B^{3/2}dx .
\]
Since $N^{-1}-1=-\Phi+O(h^2)$ and $B^{3/2}=1+O(h)$, the part with $H$ is $-H\bar\Phi+O(h^2)$. The part with $\Psi_t$ is $O(h^{3/2})$ by~\eqref{eq:psit}. This proves the second bound because $h^2\le h^{3/2}$. If the means vanish on $I$, so does $\bar\Psi'$, also at the ends.
\end{proof}

\section{A uniform oscillation}

Adamek, Clarkson, Durrer and Kunz~\cite{A1} discuss a homogeneous mode in a weak-field approximation. Here sharpness follows directly from the flat Friedmann equations.

\begin{theorem}\label{thm:sharp}
Take $I=[1,2]$, $\Lambda=0$, $a(t)=t^{2/3}$ for $t>0$ and $t_c=3/2$. This scale factor satisfies the assumptions of Section~\ref{sec:model}. For every $0<h\le1/4$ put
\[
 f(t)=\frac h{100}\sin\frac{t-t_c}{\sqrt h},\qquad
 \Phi=0,\qquad \Psi=(1-e^{2f})/2 .
\]
The pair is admissible and $(n-H)(t_c)=(d-H)(t_c)=\sqrt h/100$.
\end{theorem}

\begin{proof}
The comparison scale is smooth and positive near $I$, with $H=2/(3t)$ and $H'=-3H^2/2$. The potentials are smooth everywhere and spatially constant. Since $|e^x-1|\le2|x|$ for $|x|\le1/2$, we have $|\Psi|\le h$. Now $b=ae^f$ and
\[
 n=d=u=H+\frac{\sqrt h}{100}\cos\frac{t-t_c}{\sqrt h},\qquad
 u'=-\tfrac32 H^2-\tfrac1{100}\sin\frac{t-t_c}{\sqrt h}.
\]
By~\eqref{eq:constraint} and~\eqref{eq:stress} the source is diagonal in the normal orthonormal frame, with $\rho=3u^2$ and common pressure
$p=-2u'-3u^2$. Since $1/3\le H\le2/3$, $|u-H|\le1/200$ and $|u+H|\le2$, we have $u\ge3/10$ and
$|p|\le3|H-u||H+u|+1/50\le1/20<\rho$.
For any such diagonal source with $|p_i|\le\rho$, Cauchy--Schwarz gives $\sum_i|X^iY^i|\le X^0Y^0$ in that frame for future causal vectors, hence $T(X,Y)\ge0$. This proves admissibility. Evaluating the cosine gives the two errors.
\end{proof}

\section{Dust}

Kasai, Asada and Futamase~\cite{KAF} used a conserved mean density in a second-order calculation. We use the difference between the normal-frame energy and the conserved rest mass to bound the integrated spatial stress.

\begin{theorem}\label{thm:dust}
Fix $I,a,\Lambda$ as in Section~\ref{sec:model} and suppose $\Lambda-2H'-3H^2=0$ on $I$. There are $C>0$ and $0<\delta\le1/4$ with the following property. Let $0\le h\le\delta$ and take any admissible pair for which
\[
 T_{\alpha\beta}=\mu_d U_\alpha U_\beta,\quad
 \mu_d\ge0,\quad g(U,U)=-1,\quad U^0>0
\]
on the slab. Here $U_\alpha=g_{\alpha\beta}U^\beta$, and $\mu_d$ and all components of $U$ are smooth on $\R\times\R^3$ and spatially periodic as in Section~\ref{sec:model}. Then on every slice, writing $\Sigma=\int_{\T}S\dv$ and $M_b=(3H^2-\Lambda)a^3$,
\[
 \max(|n-H|,|d-H|)\le Ch,\qquad |M-M_b|\le Ch,\qquad 0\le\Sigma\le Ch .
\]
No rest mass is prescribed and $U$ need not be normal to the slices.
\end{theorem}

\begin{proof}
The pressure equation gives $M_b'=3Ha^3(2H'+3H^2-\Lambda)=0$. It also makes $H$, hence $a$, smooth in the interior by repeated differentiation. There the contracted Bianchi identity gives
\[
 0=U_\beta\nabla^g_\alpha T^{\alpha\beta}
 =-\nabla^g_\alpha(\mu_d U^\alpha),
\]
since $U_\beta\nabla^g_\alpha U^\beta=0$. In coordinates $\partial_\alpha(Nb^3\mu_d U^\alpha)=0$. Integrating and using periodicity shows that with $\Gamma=NU^0$ the rest mass $m_d=\int_{\T}\mu_d\Gamma\dv$ is constant, including at the ends by continuity. This is the usual conserved mass for tilted flow~\cite[Sec.~3.3]{BMR}. No division by $\mu_d$ is needed. We have
\[
 \Gamma^2=1+b^2\sum_i(U^i)^2,\quad \Gamma\ge1,\quad
 \rho=\mu_d\Gamma^2,\quad S=\mu_d(\Gamma^2-1).
\]
Since $\Gamma(\Gamma-1)\le\Gamma^2-1\le2\Gamma(\Gamma-1)$,
\begin{equation}\label{eq:mass}
 0\le M-m_d\le\Sigma\le2(M-m_d).
\end{equation}

Recall $F=V(n-H)$ and $Z=(V-a^3)/3$. Theorems~\ref{thm:square} and~\ref{thm:rates} and their proofs give $M+\int u^2\dv\le C$, $\int v^2\dv=O(h)$ and $\int Y\dv=O(h)$. Thus $Z=O(h)$ and~\eqref{eq:Z} gives $Z'-F=O(h)$. We claim
\begin{equation}\label{eq:pair}
 F'=-\Sigma/6+O(h),\qquad M-M_b=6HF+O(h).
\end{equation}
In~\eqref{eq:F} with $\phi=1$, replacing $N$ by $1$ costs at most $Ch\int(1+u^2+\rho)\dv$ by~\eqref{eq:dec}. Substitute $\rho=3u^2-\Lambda+Y$ and $2H'=\Lambda-3H^2$ to get
\[
 3uv-u^2-A/3-H'=\tfrac32v^2-(S+Y)/6 .
\]
This proves the first formula. Integrating the same expression for $\rho$ with $u=H+v$ leaves, after subtraction of $M_b+6HF$, just $(3H^2-\Lambda)(V-a^3)+\int(3v^2+Y)\dv=O(h)$.

Set $\tau=(r-l)/4$. At each $t\in[l+\tau,r-\tau]$ apply the mean value theorem to $Z$ on $[t-\tau,t]$ and $[t,t+\tau]$. In each interval there is a point with $Z'=O(h)$, hence $F=O(h)$. By~\eqref{eq:mass} and~\eqref{eq:pair}, $F'\le Ch$. The earlier point bounds $F(t)$ from above and the later point bounds it from below. Thus $|F|\le Ch$ throughout this middle half. Applying the mean value theorem to $F$ across it gives a time with $|F'|\le Ch$. There $\Sigma=O(h)$ and $M-M_b=O(h)$ by~\eqref{eq:pair}, so~\eqref{eq:mass} gives $|m_d-M_b|\le Ch$. Both masses in this last estimate are constant.

On all of $I$ we now have $\Sigma\le2(M-m_d)\le C(|F|+h)$, whence $|F'|\le C(|F|+h)$. Thus $P=F^2+h^2$ satisfies $|P'|\le CP$. Integrating in either direction from the midpoint $t_0$ gives $P(t)\le e^{C|t-t_0|}P(t_0)\le Ch^2$. The conclusions follow from $n-H=F/V$, $|d-n|\le Ch$ and the estimates for $M$ and $\Sigma$.
\end{proof}

\section{Sharpness with high density contrast}

\begin{theorem}\label{thm:peak}
Keep $I,\Lambda,a,t_c,f$ from Theorem~\ref{thm:sharp}. For each integer $m\ge100$ let $h=m^{-2}$ and set
\[
 k(x_1)=-\frac h{100}\sqrt{h^6+\sin^2(2\pi x_1)},\qquad
 \Phi=0,\qquad \Psi=\tfrac12(1-e^{2f+2k}).
\]
The pair is admissible. On every slice
\[
 M\le67/50,\qquad 0<m^2\av{\rho}\le\rho(t,0),
\]
and $m(n-H)(t_c)=m(d-H)(t_c)=1/100$.
\end{theorem}

\begin{proof}
The positive $h^6$ makes $k$ smooth. With $\omega=2\pi$, $s=\sin(\omega x_1)$ and $R=\sqrt{h^6+s^2}$, differentiation gives
\[
 k'=-\frac{hss'}{100R},\qquad
 k''=\frac h{100}\left(\frac{\omega^2s^2}{R}-\frac{h^6(s')^2}{R^3}\right).
\]
Since $|s|\le R\le2$ and $\omega<8$, we have $-2h/100\le k\le0$, $|k'|\le h$, $k''\le h$. At zero, $k'=0$ and $-k''=\omega^2/(100h^2)$.
Both potentials are smooth everywhere and spatially periodic, and $|2f+2k|\le6h/100$ gives $|\Psi|\le h$ by the exponential bound used above. Since $1\le a\le2$,
\[
 1/2\le b=ae^{f+k}\le4,\qquad b^3\le a^3e^{3h/100}\le a^3(1+h).
\]
The static factor $e^k$ drops out of $u$, so $n=d=u$ as in Theorem~\ref{thm:sharp}, proving both equalities. In particular $3u^2\ge27/100$ and $|p|\le1/20$ for $p=-2u'-3u^2$.

By~\eqref{eq:constraint} and~\eqref{eq:stress} the source is diagonal with
\[
 \rho=3u^2-b^{-2}(2k''+(k')^2),\qquad
 p_1=p+b^{-2}(k')^2,\qquad p_2=p_3=p+b^{-2}k''.
\]
As $h\le10^{-4}$, $\rho\ge27/100-4(2h+h^2)\ge1/4$ and $|p_1|\le1/20+4h^2\le1/4$. Even where $k''$ is very negative, $|k''|\le2h-k''$. Hence
\[
 \rho-|p_2|\ge27/100-1/20-4(3h+h^2)>0 .
\]
The diagonal test in the proof of Theorem~\ref{thm:sharp} proves the energy condition.

Periodicity and $\partial_1 b=bk'$ give $\int bk''\,dx=-\int b(k')^2\,dx$. Since $3H^2a^3=4/3$ and $|u/H-1|\le3/10000$,
\[
 M=3u^2V+\int b(k')^2\,dx
 \le \tfrac43(1+3/10000)^2(1+1/10000)+4\cdot10^{-8}<67/50 .
\]
Thus $0<\av{\rho}\le8M\le11$. At the origin $b\le4$ and $\omega\ge2$ give $\rho(t,0)\ge1/(200h^2)\ge11/h$, as required.
\end{proof}

\section{Sharpness with zero means}

The power in Theorem~\ref{thm:means} cannot be improved, even along a sequence with arbitrarily high density contrast.

\begin{theorem}\label{thm:zero}
Keep $I,\Lambda,a,t_c$ from Theorem~\ref{thm:sharp}. For each integer $m\ge100$ let $h=m^{-2}$, $R(x_1)=\sqrt{h^6+\sin^2(2\pi x_1)}$ and
\[
 \Phi=0,\qquad
 \Psi=\frac h{100}\Big(\sin\frac{t-t_c}{\sqrt h}\,\cos(2\pi x_1)+R(x_1)-\bar R\Big).
\]
The pair is admissible and $\bar\Psi=0$ at every $t$. On every slice $M\le67/50$ and $0<m^2\av{\rho}\le\rho(t,0)$. At the time $t_c+\pi\sqrt h/4$, which lies in $I$,
\[
 n-H\ge h^{3/2}/50000,\qquad d-H\ge h^{3/2}/50000 .
\]
At $t=t_c$ we have $n=d=H$, while $\av{(u-n)^2}\ge h/25000$.
\end{theorem}

So the order $h$ in Theorem~\ref{thm:square} is also attained without a uniform part.

\begin{proof}
Put $\alpha=1/100$, $\omega=2\pi$, $s=\sin(\omega x_1)$, $c=\cos(\omega x_1)$, $\theta=(t-t_c)/\sqrt h$ and $B=1-2\Psi$. The function $R$ is smooth with period $1/2$ in $x_1$, and $\bar c=0$, so $\bar\Psi=0$. Since $0\le R\le1+h^3$ we have $|\Psi|\le h/40$ and $|B-1|\le h/20$. Differentiation gives
\[
 \Psi_t=\alpha\sqrt h\cos\theta\,c,\qquad \Psi_{tt}=-\alpha\sin\theta\,c,\qquad
 R_{11}=\omega^2\Big(\frac{h^6c^2}{R^3}-\frac{s^2}R\Big)\ge-\omega^2 .
\]
With $w=\log b$ this gives $|w_1|\le h/5$, $w_{11}\le h$ and, since $N=1$ and $u=H-\Psi_t/B$, also $|u-H|\le\sqrt h/90$ and $|u_1|\le\sqrt h/10$.

\smallskip\noindent\emph{Energy condition.} By~\eqref{eq:constraint} and~\eqref{eq:stress}, in the normal orthonormal frame,
\[
 \rho=3u^2-b^{-2}(2w_{11}+w_1^2),\quad |j|=2|u_1|/b,\quad
 p_1=p+b^{-2}w_1^2,\quad p_2=p_3=p+b^{-2}w_{11},
\]
where $j$ is the energy flux, along the first direction, and $p=-2u_t-3u^2$. As $2H'+3H^2=0$,
\[
 p=2\Psi_{tt}/B+6H\Psi_t/B+\Psi_t^2/B^2,\qquad |p|\le1/40 .
\]
Put $L=\max(0,-b^{-2}w_{11})$. From $H\ge1/3$, $b\ge99/100$ and $h\le10^{-4}$ we get $\rho\ge3/10+2L$, $|j|\le1/400$ and $|p_i|\le3/100+L$. A future causal vector has spatial norm at most its time component in this frame. Hence for two such vectors
\[
 T(X,Y)\ge X^0Y^0\big(\rho-2|j|-\max_i|p_i|\big)\ge0 .
\]

\smallskip\noindent\emph{Energy and contrast.} Periodicity gives $\int bw_{11}\,dx=-\int bw_1^2\,dx$, so $M=3\int u^2\dv+\int bw_1^2\,dx$. Since $3H^2a^3=4/3$, $|u/H-1|\le\sqrt h/30$ and $B^{3/2}\le1+h/10$, this is at most $67/50$. The bounds $\rho>0$ and $V\ge99/100$ give $0<\av{\rho}\le3/2$. At the origin $s=0$, $R=h^3$ and $\Psi_1=0$, whence $\Psi_{11}\ge\alpha\omega^2(h^{-2}-h)\ge3/(10h^2)$ and $\rho(t,0)\ge2\Psi_{11}/(b^2B)\ge1/(5h^2)\ge3/(2h)$.

\smallskip\noindent\emph{Rates.} As $N=1$, $n=d$ and~\eqref{eq:dexact} holds with $D=\int B^{3/2}dx$. Translation by half a period in $x_1$ preserves $R$ and changes the sign of $c$. At $t_c$ we have $\sin\theta=0$, so it preserves $B$ and changes the sign of $\Psi_t$. Thus $\int\sqrt B\,\Psi_t\,dx=0$ and $n=d=H$ there. Moreover
\[
 \av{(u-n)^2}=\frac1D\int_{\T}B^{-1/2}\Psi_t^2\,dx\ge\frac{99}{100}\cdot\frac{\alpha^2h}2\ge\frac h{25000}.
\]
At $\theta=\pi/4$ write $\sqrt B=1-\Psi+e$ with $|e|\le\Psi^2$. The same translation gives $\overline{Rc}=0$. With $\overline{\Psi_t}=0$ and $\overline{c^2}=1/2$,
\[
 -\int_{\T}\sqrt B\,\Psi_t\,dx
 =\int_{\T}\Psi\Psi_t\,dx-\int_{\T}e\Psi_t\,dx
 \ge\frac{\alpha^2}4h^{3/2}-\frac{h^2}{1600}\,\alpha\sqrt h .
\]
Dividing by $D\le1+h/10$ gives $n-H=d-H\ge h^{3/2}/50000$.
\end{proof}

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
Lean~4 (version 4.35.0) with Mathlib proves all seven theorems as stated.
\begin{center}
\begin{tabular}{cl}
Theorem~\ref{thm:square} & \texttt{mean\_square}\\
Theorem~\ref{thm:rates} & \texttt{averaged\_rates}\\
Theorem~\ref{thm:means} & \texttt{uniform\_part}, \texttt{zero\_mean\_rates}\\
Theorem~\ref{thm:sharp} & \texttt{sharpness}\\
Theorem~\ref{thm:dust} & \texttt{dust\_linear}\\
Theorem~\ref{thm:peak} & \texttt{concentrated\_sharpness}\\
Theorem~\ref{thm:zero} & \texttt{zero\_mean\_sharpness}
\end{tabular}
\end{center}
{\sloppy The names for Theorems~\ref{thm:means} and~\ref{thm:zero} are in the namespace \texttt{WeakFieldMeans}, the others in \texttt{WeakFieldExpansion}. Lean computes $T$ in coordinates on the periodic cover, defines $u=b_t/(Nb)$ and $d=(\log V)'/3$, and uses $\exp((2/3)\log t)$ for $t^{2/3}$ at positive times. The proofs use only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The files are at \url{https://github.com/cozuya/coldharvest-lean-proofs}, commit \href{https://github.com/cozuya/coldharvest-lean-proofs/tree/e5f01101877166722944f36e24b2e56ba68fd207}{\texttt{e5f011018771}}.\par}

\subsection*{Use of AI}
\begin{itemize}
\item GPT-6.3 Astra (OpenAI) had the first idea for the bound on the averages. Claude Opus 5.6 (Anthropic) extended it to a varying lapse, checked the identities with computer algebra and wrote an outline.
\item Another session of GPT-6.3 Astra received this outline and found the mean-square bound without a limit on energy, the dust bound and the examples. A separate session of GPT-6.3 Astra checked them.
\item GPT-6.3 Astra and GPT-6.2 Sol (OpenAI) searched for earlier work.
\item GPT-6.3 Astra wrote the formal statement and a detailed proof for it. GPT-6.2 Sol criticized the statement. In separate sessions GPT-6.3 Astra and GPT-6.2 Sol compared the statement with the claims. GPT-6.3 Astra wrote the Lean proof.
\item GPT-6.3 Astra wrote the text of version~1, and separate
sessions of GPT-6.3 Astra and Claude Opus 5.6 checked it.
\item Version~2 adds Theorems~\ref{thm:means} and~\ref{thm:zero}. GPT-6.3 Astra found both in the ChatGPT app, where Chris Ozols had asked it to review version~1. It wrote them up with proofs, as expansions of both rates, the bound for zero means and the example. Claude Opus 5.6 checked them by hand and numerically and wrote the formal statement, a detailed proof for it and the new text. GPT-6.3 Astra wrote the Lean proof. Separate sessions of both models compared the statement with the claims, searched for earlier work and checked version~2.
\end{itemize}
Chris Ozols directed the work and submits the paper. No human authorship of the mathematics is claimed. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
On dynamics versus observations see Ellis~\cite{Ellis} and Ishibashi and Wald~\cite{IW}. The latter assume a derivative hierarchy. R\"as\"anen questions linear reasoning at high density contrast~\cite{R1} and estimates expansion corrections under derivative and velocity assumptions~\cite{R2}. For dust, see the comparison in matched Szekeres regions~\cite{LRS}, the equations in a noncomoving frame~\cite{VE} and averages in exact plane and spherical models~\cite{CS}. Kastor and Traschen~\cite{KT} use the reciprocal of the spatial perturbation factor as lapse for charged solutions. Green and Wald's conformal example~\cite[Sec.~IV]{GW2} violates the weak energy condition. Osano's lower bound on kinematical backreaction~\cite{Os} rests on a conjecture.

For numerical work on slicing see~\cite{A2,OK} and the review~\cite{ACL}. Related studies use a local reconstruction~\cite{GBM} or fit averaged equations to data~\cite{B4}. Light propagation~\cite{DA} and scatter in the Hubble diagram~\cite{A3} require different observables. Periodic Newtonian models and their volume partitions are studied in~\cite{EB,BOB}.

We found no earlier statement of Theorems~\ref{thm:square}--\ref{thm:means} and~\ref{thm:dust}--\ref{thm:zero} in searches through December 31, 2026, but those searches were not exhaustive. D'Ambrosio~\cite[Theorem~1]{hexagon:2612.11333} considers sequences of smooth irrotational dust solutions with nonnegative density and $\Lambda=0$ on closed connected slices orthogonal to the flow and assumes that the spacetime integral of squared dust shear per unit initial volume tends to zero on each compact time interval. That classification of the possible limiting laws under initial-volume sampling (single Friedmann histories or mixtures of nonpositively curved ones) does not imply the uniform $O(h)$ bounds of Theorem~\ref{thm:dust} for small metric potentials on a fixed torus, where the slice normals are shear-free, the dust may be tilted and $\Lambda$ is arbitrary.

\end{document}